\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\nim}[1]{{*}#1}

\title{The nimber $\nim n$ needs $2n$ vertices in Digraph placement:\\ a conjecture of Clow and McKay}
\author{Vamshi Jandhyala}
\date{1 December 2026 (version 2; version 1: 30 November 2026)\\[2pt] \small Preprint v2, \href{https://doi.org/10.5281/zenodo.24718202}{doi:10.5281/zenodo.24718202}; \texttt{github.com/jvvk/mathematics}, tag \texttt{digraph-placement-nimbers-v2}}

\begin{document}
\maketitle

\begin{abstract}
In Digraph placement, a partisan game introduced by Clow and McKay, the vertices of a digraph are coloured blue
(Left) and red (Right), and a move deletes the closed out-neighbourhood of a vertex of the mover's colour. Clow and
McKay showed that the nimber $\nim n$ is realised on $2n$ vertices and conjectured that no smaller digraph realises
it. We prove the conjecture: every Digraph placement game equal to $\nim n$ has at least $n$ blue and at least $n$
red vertices. The proof rests on one lemma. If a position $P$ satisfies $P\le\nim m$ and $P\not\le\nim j$ for some
$j<m$, then Left can make $j+1$ moves in a row in $P$.
\end{abstract}

\section{A question to try first}

Draw a few vertices, colour each blue or red, and add some arrows. Left moves by choosing a blue vertex and
deleting it together with every vertex it points to; Right does the same with a red vertex. Whoever cannot move
loses. A single blue vertex and a single red vertex pointing at each other form the game $\nim1=\{0\mid0\}$: whoever
moves first deletes both and wins. Four vertices make $\nim2$ (Figure~\ref{fig:stack}). Can three?

Stop and try it before reading on. The answer is no, and the reason is not counting options. In the canonical form
of $\nim2$ each player can move to $0$ and to $\nim1$, but in a digraph a single vertex can serve several purposes,
and in general a game equal to a value $X$ can look nothing like $X$'s canonical form, because reversible options
can be bypassed. The reason is a statement about tempo: in any Digraph placement game equal to $\nim n$, Left can
make $n$ moves in a row. Each move uses
up its own blue vertex, so there are at least $n$ of them; by symmetry there are at least $n$ red ones.

Clow and McKay \cite{CM} introduced Digraph placement, showed that it is universal (every short partisan game
equals some Digraph placement game) and studied $f(X)$, the least number of vertices of a Digraph placement game
equal to $X$. With Davies they proved that every game born by day $3$ needs at most $8$ vertices and some need $8$
\cite{CDM}. For nimbers they observed $f(\nim n)\le2n$ and conjectured equality \cite[Conjecture~6.4]{CM}; the
August 2026 revision of their paper still states it as open.

\section{The result}

We use the standard theory of short partisan games in normal play \cite{Siegel}: $G\ge0$ means Left wins $G$ when
Right moves first, $G\le0$ means Right wins when Left moves first, and $G\ge H$ means $G-H\ge0$. Nimbers satisfy
$-\nim k=\nim k$, and $\nim i$ and $\nim k$ are incomparable for $i\ne k$ (their difference $\nim(i\oplus k)$ is a
first-player win). A position of Digraph placement is a finite digraph with each vertex blue or red; $P/v$ denotes
the position after a move at $v$, which deletes $v$ and its out-neighbours.

\begin{theorem}\label{thm:main}
For every $n\ge1$, every Digraph placement game equal to $\nim n$ has at least $n$ blue and at least $n$ red
vertices. Hence $f(\nim n)=2n$.
\end{theorem}

The upper bound is the construction of \cite{CM}, an ordinal sum $\nim:\nim:\dots:\nim$ (Figure~\ref{fig:stack}):
pairs $(b_i,r_i)$, $i=1,\dots,n$, with arcs from each vertex of pair $i$ to its partner and to every vertex of the
pairs $i+1,\dots,n$. A move in pair $i$ by either player leaves exactly pairs $1,\dots,i-1$, so by induction the
game is $\{\nim0,\dots,\nim(n-1)\mid\nim0,\dots,\nim(n-1)\}=\nim n$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.1,>=stealth]
  \foreach \i in {1,2,3} {
    \node[circle,draw,fill=blue!25,minimum size=7mm] (b\i) at (0,1.6*\i) {$b_{\i}$};
    \node[rectangle,draw,fill=red!25,minimum size=7mm] (r\i) at (2.2,1.6*\i) {$r_{\i}$};
    \draw[<->,thick] (b\i) -- (r\i);
  }
  \foreach \i/\j in {1/2,2/3} {
    \draw[->,gray] (b\i) -- (b\j); \draw[->,gray] (r\i) -- (r\j);
    \draw[->,gray] (b\i) -- (r\j); \draw[->,gray] (r\i) -- (b\j);
  }
  \draw[->,gray] (b1) to[bend left=35] (b3); \draw[->,gray] (r1) to[bend right=35] (r3);
  \draw[->,gray] (b1) to[out=60,in=200] (r3); \draw[->,gray] (r1) to[out=120,in=-20] (b3);
  \node[right,align=left] at (3.2,3.2) {\small a move in pair $i$ deletes pairs $i,\dots,3$\\[2pt]
    \small and leaves $\nim(i-1)$; so the game is $\nim3$};
\end{tikzpicture}
\caption{The $2n$-vertex realisation of $\nim n$ for $n=3$ (blue circles are Left's, red squares Right's). The
theorem says that nothing smaller works: any realisation has at least $n$ vertices of each colour, and in fact lets each
player make $n$ moves in a row.}
\label{fig:stack}
\end{figure}

\section{Proof}

For a position $P$ let $\lambda(P)$ be the largest $k$ such that Left can make $k$ moves in a row in $P$ (Right
passing): blue vertices $v_1,\dots,v_k$ such that no $v_i$ is an out-neighbour of an earlier $v_j$, $j<i$. Then
$\lambda(P)$ is at most the number of blue vertices of $P$, and:
\begin{itemize}
\item[(M)] if $Q$ arises from $P$ by deleting vertices (by any moves of either player), then
$\lambda(Q)\le\lambda(P)$, because whether $v_1,\dots,v_k$ is a run depends only on arcs among those vertices;
\item[(R)] $\lambda(P)\ge1+\lambda(P/v)$ for every blue $v$: play $v$, then a longest run of $P/v$.
\end{itemize}

\begin{lemma}\label{lem:run}
Let $P$ be a position and $0\le j<m$. If $P\le\nim m$ and $P\not\le\nim j$, then $\lambda(P)\ge j+1$.
\end{lemma}

In words: a position that is no better for Left than $\nim m$, yet better than $\nim j$ in the sense that Left
moving first beats it, must give Left at least $j+1$ moves of tempo.

\begin{proof}
Induction on the number of vertices of $P$. Since $P\not\le\nim j$, Left moving first wins $P+\nim j$.

\emph{Left's winning move is not in the heap.} A heap move to $\nim i$, $i<j$, would leave Right to move in a
position Left wins, so $P+\nim i\ge0$, that is $P\ge\nim i$. With $P\le\nim m$ this gives $\nim i\le\nim m$ with
$i\ne m$, which is false.

So Left wins by playing a blue vertex $v$, and $P/v+\nim j\ge0$, that is $P/v\ge\nim j$. Since $P\le\nim m$, Right
moving next wins $P/v+\nim m$. Right's winning move is one of two kinds.

\emph{A heap move to $\nim i$, $i<m$,} with $P/v+\nim i\le0$, that is $P/v\le\nim i$. Then $\nim j\le P/v\le\nim i$
forces $i=j$ and $P/v=\nim j$. If $j=0$ we are done, since $v$ alone is a run. If $j\ge1$, then $P/v\le\nim j$ and
$P/v\not\le\nim(j-1)$, so by induction $\lambda(P/v)\ge j$.

\emph{A move in $P/v$ to a position $Q$} with $Q+\nim m\le0$, that is $Q\le\nim m$. Because $P/v\ge\nim j$, every
Right move in $P/v+\nim j$ leaves Left a winning reply, so Left moving first wins $Q+\nim j$, that is
$Q\not\le\nim j$. By induction $\lambda(Q)\ge j+1$, and by (M) $\lambda(P/v)\ge\lambda(Q)\ge j+1$.

In both cases $\lambda(P/v)\ge j$, so $\lambda(P)\ge j+1$ by (R). \qedhere
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $G=\nim n$. Then $G\le\nim n$, and $G\not\le\nim(n-1)$ because distinct nimbers are incomparable. The lemma with
$(m,j)=(n,n-1)$ gives $\lambda(G)\ge n$, so $G$ has at least $n$ blue vertices. Swapping the colours of $G$ gives a
Digraph placement game equal to $-G=-\nim n=\nim n$, so the same argument gives at least $n$ red vertices. \qedhere
\end{proof}

\begin{remark}
The proof gives more than the vertex count: in every Digraph placement game equal to $\nim n$, each player can
make $n$ consecutive moves. The argument uses only two features of the ruleset: a Left move consumes a blue vertex, and
deleting vertices never lengthens Left's runs. The lemma also bounds other values: any game $X$ with $X\le\nim m$ and
$X\not\le\nim j$ ($j<m$) needs at least $j+1$ blue vertices.
\end{remark}

\section*{Verification and AI use}

\texttt{verify/certificate.py} computes outcomes of $P+\nim k$ exactly by memoised search over positions and checks
the lemma on random positions and on random walks through realisations of $\nim2$, $\nim3$ and $\nim4$ with up to
eleven vertices, checking at each step that the realisation has at least $n$ vertices of each colour and a Left run
of length $n$. \texttt{verify/independent\_check.cpp} and \texttt{verify/independent\_order\_check.py} recheck the lemma
by their own exact minimax. Version 2 adds a Lean~4 formalisation of the main results (folder \texttt{lean/}): the
lemma, both vertex bounds, the construction and $f(\nim n)=2n$, with the order of games given by Conway's recursive
definition, the standard equivalent of the one above. The mathematics is unchanged from version 1. The proof was
found by Claude (Anthropic), which also wrote the certificate and the Lean formalisation; Codex (OpenAI) searched for prior work, checked the proof independently and wrote the
independent checks. The author takes responsibility for the content.

\end{document}